\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.02in]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,colorlinks=true,linkcolor={blue!40!black},citecolor={blue!40!black},urlcolor={blue!50!black}]{hyperref}
\hypersetup{
  pdftitle={Amplification of Weak EFI Pairs with Inverse-Polynomial Gaps},
  pdfauthor={Boyang Chen},
  pdfsubject={Quantum cryptography and quantum information theory},
  pdfkeywords={EFI pairs, hardness amplification, spectral thresholds, quantum meta-complexity, GapH}
}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Adv}{Adv}
\DeclareMathOperator{\negl}{negl}
\DeclareMathOperator{\poly}{poly}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\bits}{\{0,1\}}
\newcommand{\E}{\mathbb E}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\newcommand{\eps}{\varepsilon}
\newcommand{\ws}[2]{\lVert #1\rVert_{2,#2}}
\newcommand{\clamp}{\operatorname{clip}}
\title{\bfseries Amplification of Weak EFI Pairs with Inverse-Polynomial Gaps}
\author{%
  Boyang Chen\\[0.2em]
  \normalsize Tsinghua University
}
\date{}
\begin{document}
\maketitle

\begin{abstract}
An EFI pair~\cite{BCQ} consists of two efficiently samplable mixed
states that are statistically far and computationally indistinguishable.
EFI pairs are a minimal primitive for quantum cryptography. Their
existence is equivalent to that of quantum commitments and follows
from a broad class of quantum cryptographic primitives.

How far can we relax the two security requirements while preserving
this equivalence? Suppose that the trace distance is at least $\alpha$
and that every efficient distinguisher has advantage at most
$\beta+\negl(\lambda)$. Bostanci et al.~\cite{BQSY} showed that such
weak EFI pairs imply standard EFI pairs when
$\alpha^2-\sqrt{\beta}\ge c$ for a constant $c>0$.
We prove that weak EFI pairs are equivalent to standard EFI pairs
whenever $\alpha-\beta$ is at least inverse polynomial.
Our construction is uniform and achieves trace
distance $1-\negl(\lambda)$ and negligible distinguishing advantage
against uniform quantum polynomial-time adversaries.

Our proof builds on recent work on statistical polarization in the
classical~\cite{HL,Claude} and quantum~\cite{HL,Liu} settings.
We obtain a computational analogue in which the upper bound
constrains only efficient measurements.
\end{abstract}

\vspace*{\stretch{1}}
\begingroup
\setlength{\fboxsep}{8pt}
\setlength{\fboxrule}{0.5pt}
\noindent\makebox[\linewidth][c]{%
  \fbox{%
    \begin{minipage}{\dimexpr0.94\linewidth-2\fboxsep-2\fboxrule\relax}
    \small
    \textbf{AI usage statement.}
    This research draft was generated with ChatGPT, credited here as Astra 6.3, in response to prompts from Boyang Chen. Boyang Chen was motivated for this problem after seeing works by~\cite{HL,Claude,Liu}. ChatGPT Astra 6.3 and Claude Opus 5.6 were used throughout to develop the construction, derive and check the proofs, compare related work, and write the manuscript. The mathematical claims remain subject to independent verification.

    \end{minipage}%
  }%
}\par
\endgroup
\vspace*{\stretch{1.35}}
\newpage

\section{Introduction}

Brakerski, Canetti, and Qian~\cite{BCQ} asked how weak the
initial security of an EFI pair can be while still permitting
amplification. An EFI pair consists of two \emph{efficiently generated,
statistically far, computationally indistinguishable} ensembles of
quantum states. A weak EFI pair allows a computational distinguishing
advantage as large as $\beta$, even when the guaranteed statistical
distance $\alpha$ exceeds $\beta$ by only a small amount. We study the
following question.
\begin{quote}
\itshape
Do $(\alpha,\beta)$-weak EFI pairs imply EFI pairs whenever
$\alpha-\beta$ is at least inverse polynomial?
\end{quote}
We give an affirmative answer in the uniform model. This includes all
constants $\alpha>\beta$ and, for example, the gap between
$\alpha=1/2+1/\lambda$ and $\beta=1/2$.

The classical antecedent is Goldreich's equivalence between pseudorandom
generators and efficiently samplable distributions that are statistically
far and computationally indistinguishable~\cite{Gol}. In the quantum
setting, the two states can be viewed as the receiver's states in a
canonical bit commitment~\cite{BCQ,Yan}. Brakerski, Canetti, and
Qian showed that EFI pairs, quantum commitments, and semi-honest quantum
oblivious transfer are equivalent as existence assumptions~\cite{BCQ}.

For standard EFI, independent copies bring an inverse-polynomial trace
distance exponentially close to one by the fidelity bounds of Fuchs
and van de Graaf~\cite{FvdG}. A hybrid argument preserves computational
indistinguishability. For weak EFI the same repetition can also amplify
the information available to an efficient observer, so a separate step
is needed to obtain computational hiding.

\subsection{EFI pairs and the main result}

Write $W=(\rho_0,\rho_1)$ for two ensembles of mixed states, with
$W_\lambda=(\rho_{0,\lambda},\rho_{1,\lambda})$ on a common register
at security parameter $\lambda$. Their statistical distance is
\[
 d(W_\lambda)=D_{\rm stat}(\rho_{0,\lambda},\rho_{1,\lambda})
 =\tfrac12\norm{\rho_{0,\lambda}-\rho_{1,\lambda}}_1 .
\]
By the Holevo--Helstrom theorem~\cite{WatBook}, this is the
maximum distinguishing advantage over all binary measurements.

We use the uniform security convention throughout. Write
$\rho_0\approx_{c,\beta}\rho_1$ if for every uniform quantum
polynomial-time (QPT) distinguisher $\mathcal D$ there is a negligible
function $\mu_{\mathcal D}$ such that, for all sufficiently large $\lambda$,
\[
 \Adv_{\mathcal D}(W_\lambda)
 :=\left|\Pr[\mathcal D(1^\lambda,\rho_{0,\lambda})=1]
          -\Pr[\mathcal D(1^\lambda,\rho_{1,\lambda})=1]\right|
 \le \beta(\lambda)+\mu_{\mathcal D}(\lambda).
\]
The distinguisher receives one copy and no advice. Its algorithm is
fixed across lengths. We write $\rho_0\approx_c\rho_1$ when $\beta=0$.

\begin{definition}[EFI pair]\label{def:efi}
A pair $W=(\rho_0,\rho_1)$ is an \emph{EFI pair} if it satisfies three
conditions~\cite{BCQ}.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item \emph{Efficient generation.} One uniform QPT algorithm generates $\rho_{b,\lambda}$ on input $(1^\lambda,b)$.
\item \emph{Statistical farness.} Eventually $d(W_\lambda)\ge 1/q(\lambda)$ for some positive polynomial $q$.
\item \emph{Computational indistinguishability.} $\rho_0\approx_c\rho_1$.
\end{enumerate}
\end{definition}

\begin{definition}[Weak EFI pair]\label{def:weak}
For $\alpha,\beta\colon\mathbb N\to[0,1]$, a pair $W=(\rho_0,\rho_1)$
is an \emph{$(\alpha,\beta)$-weak EFI pair} if it satisfies the efficient
generation condition of Definition~\ref{def:efi} and
\[
 d(W_\lambda)\ge\alpha(\lambda)
 \qquad\text{and}\qquad
 \rho_0\approx_{c,\beta}\rho_1 ,
\]
where the distance bound holds for all sufficiently large $\lambda$.
\end{definition}

\begin{theorem}[Weak EFI implies EFI]\label{th:main}
Suppose $\alpha(\lambda)-\beta(\lambda)\ge 1/p(\lambda)$ for some
positive polynomial $p$ and all sufficiently large $\lambda$.
If $(\alpha,\beta)$-weak EFI pairs exist, then EFI pairs exist.

More precisely, given a generator for any such weak EFI pair and $p$,
one can construct a uniform QPT generator for an EFI pair
$\Sigma=(\sigma_0,\sigma_1)$ satisfying
\[
 D_{\rm stat}(\sigma_{0,\lambda},\sigma_{1,\lambda})
 \ge 1-\exp(-\Omega(\lambda)),
 \qquad \sigma_0\approx_c\sigma_1 .
\]
\end{theorem}

The construction does not evaluate $\alpha$ or $\beta$. Conversely,
every EFI pair is a $(1/q,0)$-weak EFI pair for some polynomial $q$.
Thus the two existence assumptions are equivalent in the uniform model.

\paragraph{Classical precedent.}
For efficiently samplable classical distributions, Naor and
Rothblum~\cite{NR} showed that an inverse-polynomial gap
between statistical distance and efficient distinguishing advantage
already implies one-way functions. Their argument uses distributional
inversion~\cite{IL}. Given the classical sample $y=G_b(r)$, one can
run an approximate distributional inverter for $(b,r)\mapsto G_b(r)$
repeatedly on the same $y$ to estimate the more likely bit.
Berman et al.~\cite{BDRV} give another derivation
via average-case hardness of Statistical Difference. In the quantum
problem the test receives one register. Rerunning a measurement on
that register can change its state. Our reduction prepares auxiliary
copies of known sources and uses the challenge only in the final test.

\subsection{Earlier amplification bounds}

Bostanci, Qian, Spooner, and Yuen~\cite{BQSY} gave a quantum XOR lemma and used it to polarize EFI
pairs. For an $(\alpha,\beta)$-weak EFI pair $W$, let $W^{\oplus r}_x$
encode a uniform $r$-bit string of parity $x$ by independent uses of $W$.
Their bound and the trace-norm identity give
\[
 d(W^{\oplus r})=d(W)^r,\qquad
 W^{\oplus r}_0\approx_{c,\beta^{r/2}} W^{\oplus r}_1.
\]
The square root in the computational bound comes from converting a
distinguishing advantage to a success probability in a commitment
game~\cite{BQSY,HMY}. Restoring constant statistical distance by the
fidelity argument can take order $\alpha^{-2r}$ copies. The resulting
hybrid bound thus contains the factor $(\sqrt{\beta}/\alpha^2)^r$.
For $\alpha=1/2+1/\lambda$ and $\beta=1/2$, this factor grows with $r$
at large $\lambda$.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Reference & Sufficient condition on $(\alpha,\beta)$ \\
\midrule
Brakerski, Canetti, and Qian~\cite{BCQ}
  & $\alpha\ge 1/p,\quad\beta=\negl(\lambda)$ \\
Bostanci et al.~\cite{BQSY}
  & $\alpha^2-\sqrt\beta\ge c$ \\
From Bostanci et al.~\cite{BQSY}
  & $\alpha\ge 1-1/(32\lambda^4p^4),\quad\beta\le 1-1/p$ \\
\midrule
Theorem~\ref{th:main} (uniform EFI) & $\alpha-\beta\ge 1/p$ \\
\bottomrule
\end{tabular*}
\caption{Sufficient conditions for $(\alpha,\beta)$-weak EFI to imply EFI, with $p=p(\lambda)$
polynomial and $c>0$ constant. The first row is the standard starting
point. Each reference uses its own adversary model.}
\label{tab:efi}
\end{table}

The third row of Table~\ref{tab:efi} also covers
$\alpha\ge 1-\negl(\lambda)$ and $\beta\le 1-1/p$, since any
negligible function is eventually smaller than $1/(32\lambda^4p^4)$.

We construct a $(1-8K^{-100},1-K^{-24})$-weak EFI pair $P$
for a polynomially bounded $K\ge\lambda$.
This leaves room for $K^{26}$ XOR repetitions. The statistical loss
is then at most $8K^{-74}$ while the uniform repetition theorem
of Bostanci et al.~\cite{BQSY} gives negligible computational advantage.

\paragraph{Advice and the order of quantifiers.}
Brakerski, Canetti, and Qian allow quantum advice by default and
describe how their reductions preserve the advice
model~\cite{BCQ}. A particularly
close formulation of weak EFI appears in the work of Cavalar, Goldin,
Gray, Hiroka, Hsieh, and Morimae on state
verification~\cite{CGG}.
They measure an inverse-polynomial loss from the \emph{actual} trace
distance, a special case of our threshold notation. Their generator and test receive a
common logarithmic-length advice string, and each test must incur the
loss at infinitely many lengths. Theorem~\ref{th:main} assumes an
advice-free generator and an eventual bound for every uniform test.
An infinitely-often guarantee alone would leave lengths at which the
reduction has no hardness hypothesis.

\subsection{Related problems}

\paragraph{Statistical polarization.}
Classical Statistical Difference (SD) and Quantum State Distinguishability
(QSD) ask whether the distance between two circuit outputs is at least
$a$ or at most $b$. The polarization lemmas of Sahai and
Vadhan~\cite{SV} and Watrous~\cite{Wat} cover constants with $a^2>b$.
For classical oblivious black-box polarization, Holenstein and
Renner~\cite{HR05} proved that this condition is also necessary.
In their model, the transformation fixes its queries before sampling
and outputs the samples together with an auxiliary string.

For thresholds that depend on the input length $n$, Berman et
al.~\cite{BDRV} showed that SD is in SZK when $a^2-b\ge 1/\poly(n)$.
For QSD, Liu~\cite{Liu25} reports containment in QSZK via the quantum
Jensen--Shannon divergence under the condition
$a^2-\sqrt{2\ln 2}\,b\ge 1/\poly(n)$. Hu and Liu~\cite{HL} subsequently
removed the factor $\sqrt{2\ln 2}$, showing that $a^2-b\ge 1/\poly(n)$
suffices.

The completeness of entropy difference for statistical zero
knowledge~\cite{GV,BST} also underlies results for general gaps $a-b$.
Hu and Liu~\cite{HL} approximate distance by signed combinations
of Jensen--Shannon divergences, obtaining QSD in QSZK and SD in SZK
for $a-b=\Omega(1/\log n)$. A research
note by Claude~\cite{Claude} gives a related classical argument
for all constant gaps. Liu~\cite{Liu}
uses a log-determinant integral and Schur complements to reduce QSD to
Quantum Entropy Difference for inverse-polynomial $a-b$.

The distinction for EFI is the meaning of the upper bound. A QSD
reduction controls the output on inputs with \emph{small trace distance}.
A weak EFI pair can have trace distance one even when $\beta$ is small. To use a
successful test on the transformed pair, we must turn it into an
efficient measurement on one copy of the original state. Liu's use
of matrix integrals motivates the change of scale in
Section~\ref{sec:measurement}. We also need an error bound for the
measurement that survives this change of scale.

\paragraph{Quantum meta-complexity.}
The parameters in Table~\ref{tab:efi} matter when a reduction produces
two ensembles with only partial statistical separation. Cavalar et
al.~\cite{CCC} characterize EFI through
average-case hardness of a robust gap problem for G\'acs' quantum
algorithmic entropy~\cite{Gacs}. Their $\mathsf{GapH}^{\eps}$ formulation
uses a superlogarithmic entropy gap, a balanced promise, and negligible distinguishing advantage between
the conditional ensembles given one copy. The sampler may use logarithmic
advice. Batra~\cite{Batra} obtains a uniform
sampler via single-copy pseudorandom states, retaining security against
nonuniform tests with quantum advice. In a different characterization,
Cavalar et al.~\cite{CCGJ} relate infinitely-often
EFI to inverse-polynomial classification error on $\mathsf{GapKH}$,
which replaces the low-entropy condition $H^{1-\eps}\le r$ with a
short exact description $K^0_{\mathrm{net}}\le r$. These results
illustrate why an application of Theorem~\ref{th:main} must specify
both how to sample the pair and which tests satisfy the advantage bound.
In particular, efficient sampling of a balanced mixture need not supply
efficient samplers conditioned on its promise cases.

We show that weak and strong hardness of $\mathsf{GapH}$ are
equivalent as existence assumptions in the uniform model
(Theorem~\ref{th:gaph}). For example, take the low-complexity
condition to be $H^{1-2^{-\lambda}}\le r$ and the entropy gap to be
$12\lceil\log\lambda\rceil$ bits. If a balanced uniform family forces
every uniform QPT classifier given one copy to err with probability
at least $1/\lambda$, then EFI pairs exist. Conversely,
EFI gives a balanced family with
the same gap on which no such classifier beats guessing by more than
a negligible amount.

The reduction in Section~\ref{sec:gaph} samples the entire family
and compares its average state with the maximally mixed state after
applying the same public random Clifford and discarding qubits.
The high-complexity part becomes nearly maximally mixed. The
low-complexity part retains most of its weight in a small subspace.
This gives a weak EFI pair without computing the complexity of any
sample.

\subsection{Proof strategy and notation}

\paragraph{Using the weak EFI guarantee.}
Fix the weak EFI generator $\mathsf{Gen}$ and the polynomial $p$ from
Theorem~\ref{th:main}. By increasing $p$ if needed we may assume it
has positive integer coefficients. Choose a polynomial-time computable dyadic
$\Delta$ with $1/(4p)\le\Delta\le1/(2p)$, rounding $1/(2p)$ down
to a power of two. For each fixed uniform QPT distinguisher
$\mathcal D$, the negligible term in Definition~\ref{def:weak} is
eventually at most $1/(2p)$. Consequently
\begin{equation}\label{eq:loss}
 \Adv_{\mathcal D}(W_\lambda)
 \le \beta(\lambda)+\frac{1}{2p(\lambda)}
 \le \alpha(\lambda)-\Delta(\lambda)
 \le d(W_\lambda)-\Delta(\lambda).
\end{equation}
This is the only use of the input security bounds in the reduction.
Since the thresholds need not be computable, an efficiently generated pair satisfying
$\Adv_{\mathcal D}(W_\lambda)\le d(W_\lambda)-\Delta(\lambda)$
for every uniform QPT $\mathcal D$ also fits
Definition~\ref{def:weak} with $\alpha(\lambda)=d(W_\lambda)$ and
$\beta(\lambda)=\max\{0,\alpha(\lambda)-\Delta(\lambda)\}$.

\paragraph{Amplifying statistical distance.}
We first construct a $(1-8K^{-100},1-K^{-24})$-weak EFI pair $P$,
where $K\ge\lambda$ is polynomially bounded. The statistical guarantee
follows from decoding. For computational security we show that a
nearly perfect predictor for $P$ yields an efficient measurement
within $\Delta/2$ of the Helstrom advantage on $W$, contradicting
\eqref{eq:loss}. Given only the preparation circuits, such a
measurement is known with linear space and exponential
time~\cite{LLW}. The predictor supplies the additional
operations that let us use polynomial time.

We suppress $\lambda$, write $\log$ for base two and $\ln$ for natural
logarithms, and use $\norm{\cdot}$ for the operator norm.
For a state $\rho$ write $\ws{X}{\rho}=\norm{X\sqrt\rho}_2$, where
$\norm{\cdot}_2$ is the Hilbert--Schmidt norm. Let $k\ge1$ be the
number of output qubits after padding to a power of two. Set $\pi=I/2^k$
and use the three efficiently prepared sources
\begin{equation}\label{eq:src}
 \omega=(\rho_0+\rho_1+2\pi)/4,\qquad
 \tau_j=(\rho_j+\omega)/2\quad(j=0,1).
\end{equation}
They satisfy $\omega/2\le\tau_j\le 5\omega/2$, and their natural
logarithms have spectrum in $[-B,0]$ for $B=k+2$.
Put $A=\tau_0-\tau_1=(\rho_0-\rho_1)/2$. Thus $\norm A_1=d(W)$,
and a Hermitian contraction $M$ gives signed advantage $\Tr AM$ via
the effect $(I+M)/2$.

\paragraph{From a decoder to spectral tests.}
For each source in~\eqref{eq:src}, Section~\ref{sec:split} splits a
purification of many copies by a random Clifford, following the
decoupling method~\cite{ADHW,DBWR}. A Pauli code encodes a message in
the source and one part of its purification. A statistical decoder
recovers the message with small error by the packing bound
of Hayashi and Nagaoka~\cite{HN}. We ask an efficient predictor for
just one bit at a public position. High success lets us recover the
whole word coherently. As in the coding converse of Wang and
Renner~\cite{WR}, checking a decoded word against the transmitted
message gives a binary test. The key step here is to replace the
retained part of the purification by a maximally mixed state
\emph{before} running that test. Decoupling preserves success on the
large eigenvalues, and a trace bound limits acceptance on the small ones.

\paragraph{From spectral tests to one measurement.}
Section~\ref{sec:slice} sums the tests over thresholds to approximate
the negative logarithm of a product state. The first-order component
of the quantum Hoeffding decomposition~\cite{GB} extracts a one-copy
observable. Its error is small in the state-weighted norm, which
allows large errors on rare eigenvectors. Section~\ref{sec:measurement}
combines three such estimates using a truncated relative exponential
and a regularized resolvent. The inequalities relating $\tau_j$ to
$\omega$ allow us to control the final advantage in the same weighted
norm. All auxiliary states have known preparations, so the reduction
needs no quantum advice. Section~\ref{sec:finish} chooses the parameters
and applies uniform quantum parallel repetition~\cite{BQSY}.

\section{Threshold measurements from a code}\label{sec:split}

Fix a source $\rho$ in \eqref{eq:src}. Use $N$ independent copies, with
$N$ a power of two to be fixed later. Write $K=Nk$, $R=\rho^{\otimes N}$
and $b=\lceil100\log K\rceil$. We take $K\ge 2^{12}$ and $K\ge\lambda$.
The threshold $s$ ranges from $0$ to $K-1$. The objective is an effect
$T_s$ on the $K$-qubit register $A_0$ of $R$ which accepts the part of
$R$ on eigenvalues above $2^{-s+b}$, yet has trace at most $2^{s+b}$.

\subsection{Splitting a purification}
Take a known efficient purification of $R$ on $A_0$ and a purifying
register. Pad the latter with zeros to $2c+s$ qubits, choosing $c$ at
least its original length. Apply a random Clifford on the padded register
and split its output into $C,D$ with dimensions $d_C=2^c$ and
$d_D=2^{c+s}$. Discard $D$ and call the resulting state on $A_0 C$
$\theta_U$. For every Clifford $U$ we have
\begin{equation}\label{eq:rank}
 \operatorname{rank}(\theta_U)\le d_D,\qquad
 \Tr_C\theta_U=R.
\end{equation}
We publish $U$. We use the Clifford two-design property~\cite{DCEL}
and efficient indexing~\cite{KS}. For a group of size $g$ modulo phases,
sample $\lceil\log g\rceil$ fair bits and reduce the integer modulo $g$.
Each probability is at most twice the uniform one, which suffices for
the nonnegative second moment below. This uses worst-case polynomial time.

\begin{lemma}\label{lem:split}
Let $P_s$ project onto eigenvalues of $R$ at least $2^{-s+b}$.
With $P=P_s\otimes I_C$, $Q=I-P$, and $\pi_C=I_C/d_C$,
\[
 \E_U\norm{\theta_U-(P_s R P_s)\otimes\pi_C-Q\theta_U Q}_1
   \le 3\sqrt2\,2^{-b/2}.
\]
\end{lemma}
\begin{proof}
Write $X_U=\theta_U-R\otimes\pi_C$. Under the exactly uniform Clifford
distribution, the two-copy swap calculation of Abeyesinghe et
al.~\cite{ADHW} gives
\[
 \E_{\rm unif}\Tr\theta_U^2
 =
 \frac{d_C(d_D^2-1)}{d_C^2d_D^2-1}\Tr R^2+
 \frac{d_D(d_C^2-1)}{d_C^2d_D^2-1}.
\]
Indeed, twirling the swap on $C$ tensored with the identity on the
two $D$ registers gives a linear combination of the identity and the
full swap on $CD$. The traces against these two operators determine the
displayed coefficients. The first coefficient is at most $1/d_C$ and
the second is at most $1/d_D$. Subtracting $\Tr R^2/d_C$ bounds
$\E_{\rm unif}\norm{X_U}_2^2$ by $1/d_D$. Our actual distribution
therefore gives at most $2/d_D$.
Since $\operatorname{rank}(P_s)\le 2^{s-b}$, Cauchy--Schwarz gives
$\E\norm{PX_U}_1\le\sqrt{2\operatorname{rank}(P_s)d_C/d_D}$.
Expand the difference in the statement as
$PX_UP+PX_UQ+QX_UP$, using $[P_s,R]=0$. Each term has trace norm
at most $\norm{PX_U}_1$. This also controls coherences between the two
spectral regions.
\end{proof}

\subsection{A binary challenge at every threshold}
Let $\ell=K-s-b$. If $\ell\le0$ the challenge simply reveals the bit,
and we will use $T_s=I$. Otherwise draw a uniform binary matrix $G$ of
size $2(K+c)\times\ell$. For $x\in\bits^\ell$ write
\[
 \theta_{U,G,x}=P_{Gx}\theta_U P_{Gx}^\dagger ,
\]
where $P_{Gx}$ is the Pauli with that index on $A_0 C$.
For a specified position $i$ sample $x$ uniformly subject to $x_i$
being the challenge bit. Output the classical labels $U,G$ together
with the encoded state. No other message bits are disclosed.

For fixed $U,G$, consider the square-root measurement on the support
projectors of the codewords. If $\Pi$ is the support projector of
$\theta_U$, the Hayashi--Nagaoka inequality~\cite{HN} bounds
the error on message $x$ by
$4\sum_{y\ne x}\Tr[(P_{Gy}\Pi P_{Gy}^\dagger)\theta_{U,G,x}]$.
For $x\ne y$ the index $G(x-y)$ is uniform. The Pauli twirl and
\eqref{eq:rank} bound the expected error by
\[
 4\,2^\ell d_D/(2^K d_C)=4\,2^{-b}.
\]
The measurement can decode the whole word and hence any bit. The
statistical distance for each position is at least $1-8\,2^{-b}$.

Define the pair $P$ by publicly choosing an entry of
$(\tau_0,\tau_1,\omega,\omega)$ uniformly, choosing $s$ uniformly,
and, when $\ell>0$, choosing $i$ by reducing a uniform integer in
$\{0,\ldots,K-1\}$ modulo $\ell$ and adding one. Publish the entry
index, $s$ and $i$, then run the corresponding experiment. Every valid
triple has probability at least $1/(4K^2)$. Orthogonality of the labels gives
\begin{equation}\label{eq:stat}
 d(P)\ge 1-8\,2^{-b}.
\end{equation}

\subsection{Extracting effects from a predictor}
Suppose a uniform QPT test has advantage at least $1-z$ on $P$,
where $z=K^{-24}$. For now fix the better of its two orientations as
a bit predictor. Section~\ref{sec:finish} removes this choice.
The average error is at most $z/2$. At each fixed source index,
threshold and valid index $i$ the error, averaged over $U,G,x$, is
at most $2K^2z$.

For $\ell>0$ use the predictors for all positions coherently on the
same encoded register. Each time, run the circuit with fresh work
qubits, copy the output into a new bit and undo the circuit. If the
error on a particular purified input is $p_i$, the result on that input
differs in Euclidean norm from appending the correct bit and doing
nothing else by $\sqrt{2p_i}$. This follows by separating the correct
and incorrect output subspaces before uncomputation. In a telescoping
comparison use the ideal operations before the changed step and the
actual operations afterwards. Averaging the norm error and using
concavity of the square root bounds the probability of an erroneous
word by $2K^2\sqrt z=2K^{-10}$. This gives an efficient POVM
$\{M_x^{U,G}\}_x$ with $\sum_x M_x^{U,G}=I$.

We use the decoder agreement test of Wang and Renner~\cite{WR} with a change to the decoder's input.
Define $T_s$ on a fresh $A_0$ input by appending $\pi_C$, sampling
$U,G,x$ independently with $x$ uniform, applying $P_{Gx}$, decoding
with the indicated public labels, and accepting exactly on output $x$.
In this test the register $C$ has been replaced by an independent
maximally mixed state. The sampled $U$ is only a label for the decoder.

The trace constraint below is the analogue of a dimension budget
in spectral source coding~\cite{DL}. Here the decoder
determines the effect, which need not commute with $R$.

\begin{lemma}\label{lem:threshold}
For every $s$, including the case $T_s=I$ for $\ell\le0$, we have
\begin{align}
 \Tr T_s &\le 2^{s+b},\label{eq:tr}\\
 \Tr[(I-T_s)P_s R P_s]&\le 3K^{-10},\label{eq:heavy}\\
 \Tr[T_s L_s R L_s]&\le 2^{-b},
 \qquad L_s=\mathbf1_{\{R\le2^{-s-2b}I\}}.\label{eq:light}
\end{align}
\end{lemma}
\begin{proof}
For $\ell>0$, summing the POVM traces gives
$\Tr T_s=2^{-\ell}d_C^{-1}\Tr I_{A_0 C}=2^{K-\ell}$.
For \eqref{eq:heavy}, use the failure effect
$I-P_{Gx}^\dagger M_x^{U,G}P_{Gx}$ on the decomposition in
Lemma~\ref{lem:split}. The $Q\theta_U Q$ term is positive and can be
dropped from the lower bound on total failure. Thus heavy failure is
at most $2K^{-10}+3\sqrt2\,2^{-b/2}$. For $\ell\le0$ the first two
bounds are immediate. In both cases the trace budget implies
\eqref{eq:light} by $L_s R L_s\le 2^{-s-2b}I$.
\end{proof}

\section{Recovering one-copy logarithms}\label{sec:slice}

Define $X=(\ln 2)\sum_{s=0}^{K-1}(I-T_s)$ and $Z=-\ln\rho$.
With $Z_i$ acting at position $i$ we claim
\begin{equation}\label{eq:whole}
 \ws{X-\sum_i Z_i}{R}\le 10b .
\end{equation}
To see this, let $p$ be an eigenvalue of $R$ sampled with spectral
probability, with corresponding unit eigenvector $v$, and put $y=-\log p$.
Compare $(I-T_s)v$ with $\mathbf1_{\{s<y\}}v$. On the heavy and
light regions the squared error averaged over the corresponding
eigenvectors with their original weights is bounded by
$3K^{-10}+2^{-b}$, since effects square to at most themselves.
The triangle inequality in the weighted Hilbert space bounds the sum
of these far-region errors in norm by
$K\sqrt{3K^{-10}+2^{-b}}$. At each $v$ at most $3b+2$ remaining
thresholds contribute, each with norm at most one.
The count $\sum_s\mathbf1_{\{s<y\}}$ differs from $y$ by at most
$1+(y-K)_+$. The tail $\Pr[y\ge K+u]\le2^{-u}$ implies a constant
second moment for $(y-K)_+$. Multiplying by $\ln 2$ proves
\eqref{eq:whole}. The argument allows noncommuting $T_s$.

Let $X_i^{\rm sl}$ be the one-site slice of $X$ obtained by inserting
$\rho$ in all slots except $i$, i.e.\ taking the partial expectation
against $\rho^{\otimes(N-1)}$. Define $x=\Tr RX$ and
\[
 H=\frac1N\sum_{i=1}^N X_i^{\rm sl}-(1-1/N)xI .
\]
Both the scalar term and the slices can be implemented as operator
compressions by preparing the specified copies coherently. No numerical
estimate of $x$ or $S(\rho)$ is needed.

\begin{lemma}\label{lem:one}
With $L_\rho=\ln\rho$ and
$\widehat L_\rho=\clamp_{[-B,0]}(-H)$, we have
\[
 \ws{\widehat L_\rho-L_\rho}{\rho}\le20b/\sqrt N .
\]
The controlled evolutions of $\widehat L_\rho$ can be implemented
uniformly at any inverse-polynomial error for polynomial times.
\end{lemma}
\begin{proof}
We use the one-site projections in the quantum Hoeffding
decomposition of Gu\c{t}\u{a} and Butucea~\cite{GB}.
Put $Y=X-\sum_iZ_i$, $y_0=\Tr RY$. In the inner product
$\langle F,G\rangle_R=\Tr RF^\dagger G$, the subspaces of centered
one-site operators at different positions are orthogonal by independence.
The orthogonal projection of $Y$ onto the $i$th such subspace is
$Y_i^{\rm sl}-y_0 I$, embedded at that site. This follows by testing
against an arbitrary centered one-site operator. Hence
\[
 \sum_i\ws{Y_i^{\rm sl}-y_0 I}{\rho}^2\le\ws{Y}{R}^2,\qquad
 H-Z=\frac1N\sum_i(Y_i^{\rm sl}-y_0 I)+\frac{y_0}{N}I .
\]
Cauchy--Schwarz and \eqref{eq:whole} give the bound before clipping.
In eigenbases of $-H$ on the left and $L_\rho$ on the right, the
squared weighted error is a sum of squared scalar differences times
nonnegative weights. Clipping towards the interval containing the
second spectrum decreases every summand.

For implementation, a block encoding of $F$ with normalization $a$
is a unitary with clean ancillary block $F/a$. We use the linear
combination and product rules of Gily\'en et al.~\cite{GSLW}.
Each measurement effect
is the compression of a projector $U^\dagger\Pi U$, using the coherent
implementation of the circuit. Further compressions produce the slices
and $xI$. Weighted sums use a selector with probabilities proportional
to the absolute coefficients times the respective normalizations, with
signs on the selected branches. This gives a block encoding of $H$
with normalization $O(K)$. All indices, probabilities and preparations
are uniform. We may pad a normalization with cancelling terms.

For detail on simulation, let $V$ encode $H/a$. The Hermitian unitary
with off-diagonal blocks $V,V^\dagger$ compresses to $H/a$ on a plus
qubit and clean ancillas. Call it $J$. Apply $\exp(iuJ)$ to fresh
ancillas and discard them. On arbitrary inputs including references,
the first-order term is the commutator with $H/a$ times $iu$, with
diamond error $O(u^2)$ by Taylor expansion. Taking $u=ta/m$ for $m$
steps gives error $O(t^2a^2/m)$ for evolution by $H$. The identity
$J^2=I$ allows each short evolution by controlled $J$ and a rotation.
The controlled construction uses a control projector tensored with $J$.
Phase estimation on a rescaled $H$, followed by a phase for the clipped
estimate and uncomputation, implements the claimed evolution. The
clipped scalar is Lipschitz, so precision $\eta/(10(1+|t|))$ and
failure probability $O(\eta^2)$ with small enough constants suffice
for error $\eta$ by bounding the vector error on each eigenspace.
All later circuits are first described using ideal controlled
evolutions. Substitute fresh simulations of both signs of time call by
call, allocating a polynomially smaller diamond error to each. This
also covers inverse calls inside a larger coherent circuit.
\end{proof}

\section{A measurement stable under weighted errors}\label{sec:measurement}

\begin{proposition}\label{prop:test}
There is an efficiently specified $\eta=1/\poly(k,1/\Delta)$ such
that the following holds. Suppose for each $r\in\{\tau_0,\tau_1,\omega\}$
we have controlled evolutions for a Hermitian $\widehat L_r$ with
spectrum in $[-B,0]$ and $\ws{\widehat L_r-\ln r}{r}\le\eta$.
Then a uniform algorithm with these operations achieves advantage
at least $d(W)-\Delta/2$ on $W$. All overheads are polynomial.
\end{proposition}

We prove the proposition below. A weighted estimate does not bound
$\Tr\exp(\widehat L_r)$. We use the true $\omega$ as the weight
throughout the analysis. In particular, the proof never treats the
exponential of an estimated logarithm as a normalized state.

\subsection{A relative spectral filter}
Holmes et al.~\cite{HMS} approximate a truncated exponential
of energy differences by a Fourier series for thermal-state preparation.
We apply a related filter to differences of log eigenvalues. Here the
cutoff error will be measured after right multiplication by $\sqrt\omega$.

Let $\zeta=\Delta/1000$ and $R_*=\zeta^{-2}$. On $[-2B,2B]$ define
$f(x)=\exp(x/2)c(x)$, where $c(x)$ is one up to $\ln R_*$, decreases
linearly to zero by $\ln R_*+1$, and remains zero thereafter. Extend
periodically, tapering both endpoints to zero on extra unit intervals.
Choose a trigonometric polynomial
$f_0(x)=\sum_h a_h e^{it_h x}$ with uniform error at most $\zeta$.
For period $T=4B+2$ the degree-$p$ Fej\'er
mean has error $O(T\operatorname{Lip}(f)\ln(p+2)/(p+1))$ by the
first absolute moment of its kernel. Both supremum and Lipschitz
constant of $f$ are $O(1/\zeta)$. One can double $p$ until a bound
is met, or take $p=\lceil(100T/\zeta^2)^3\rceil$. Compute the
coefficients by uniform Riemann sums, allocating error at most
$\zeta/(4(2p+1))$ per coefficient. The integrands have polynomial
Lipschitz constants and all scalar functions can be evaluated to
the required precision in polynomial time.

Fix an efficiently computed power of two $P_0\ge1024$ bounding
$B,1/\zeta,\sum_h|a_h|,\max_h|t_h|$ and the number of terms, with
$P_0=\poly(k,1/\Delta)$. Use
\begin{equation}\label{eq:precision}
 \nu=P_0^{-4},\qquad \eta=\zeta P_0^{-16}.
\end{equation}
These choices precede the choice of $N$. Define
\[
 F_j=\sum_h a_h e^{it_h L_{\tau_j}} e^{-it_h L_\omega},
 \quad C=F_0^\dagger F_0-F_1^\dagger F_1,\qquad
 A'=\sqrt\omega\, C\sqrt\omega .
\]
A hat on a formula means that every logarithm is replaced by its
estimate. Both $F_j$ and $\widehat F_j$ have norm at most $P_0$.

In the eigenbases of $\tau_j$ and $\omega$, the $(a,b)$ entry of
$F_j\sqrt\omega$ is $f_0(\ln a-\ln b)\sqrt b\langle a|b\rangle$,
where eigenvalues label basis elements with multiplicities.
Changing $f_0$ to $f$ costs at most $\zeta$ in Hilbert--Schmidt norm
because $\sum_{a,b}b|\langle a|b\rangle|^2=1$.
The untruncated exponential gives $\sqrt{\tau_j}$ exactly.
For $K_j=\sqrt{\tau_j}\omega^{-1/2}$ we have $\norm{K_j}^2\le5/2$.
The squared mass discarded by the cutoff is bounded by
\[
 \sum_{a>R_* b} b|\bra a K_j\ket b|^2
 \le R_*^{-1}\sum_a a\sum_b|\bra a K_j\ket b|^2\le 5/(2R_*).
\]
It follows that $\norm{F_j\sqrt\omega-\sqrt{\tau_j}}_2\le3\zeta$.
Using $\norm{U^\dagger U-V^\dagger V}_1
\le(\norm U_2+\norm V_2)\norm{U-V}_2$ gives
\begin{equation}\label{eq:sur}
 \norm{A'-A}_1\le14\zeta,\qquad \norm{A'}_1\le2 .
\end{equation}

\subsection{Regularization and change of scale}
For a positive definite $T$ and Hermitian $S$, consider
\[
 R_t=(S+i(\nu T+tI))^{-1},\qquad
 M(S,T)=\frac2\pi\int_0^\infty\Rea R_t\,dt .
\]
Here $\Rea X=(X+X^\dagger)/2$ and $\Ima X=(X-X^\dagger)/(2i)$.
For $t>0$ we have $\norm{R_t}\le1/t$ and
$\Rea R_t=R_t^\dagger S R_t$.

The next lemma also follows from the integral representation
and imaginary-part bounds for the logarithm of a dissipative
operator~\cite{GMN}, since
$M(S,T)=I-(2/\pi)\Ima\log(S+i\nu T)$ for the principal matrix logarithm.
We give a direct finite-dimensional proof.

\begin{lemma}\label{lem:contract}
$M(S,T)$ is a Hermitian contraction for every such $S,T$.
\end{lemma}
\begin{proof}
Put $Y=\nu T-iS$. Then $\Rea Y>0$ and
$\Rea R_t=\Ima(Y+tI)^{-1}$. Integrate $(Y+zI)^{-1}$ around a quarter
disk in the first quadrant of radius $a$. The arc integral approaches
$i\pi I/2$ since the integrand is $z^{-1}I+O(|z|^{-2})$. Thus
\[
 \int_0^a\Ima(Y+tI)^{-1}\,dt
 =
 \int_0^a\Rea(Y+itI)^{-1}\,dt-\frac{\pi}{2}I+o(1).
\]
The right-hand integrand is positive since the inverse of a strictly
accretive matrix is strictly accretive. This gives the lower bound.
Applying it to $Y^\dagger$ gives the upper bound.
\end{proof}

Use $M=M(A',\omega)$ and
$\widehat M=M(\sqrt{\widehat T}\widehat C\sqrt{\widehat T},\widehat T)$
with $\widehat T=\exp(\widehat L_\omega)$. In either case
$e^{-B}I\le T\le I$ and $\norm S\le 2P_0^2$. Choose
\[
 t_0=\zeta\nu e^{-B}/10,\qquad t_1=20P_0^2/\zeta,\qquad
 L=\ln(t_1/t_0)\le 2P_0 .
\]
Truncation to this interval costs at most $\zeta$ in operator norm,
by $\norm{R_t}\le e^B/\nu$ near zero and
$\norm{\Rea R_t}\le 2P_0^2/t^2$ at infinity.

Put $R_t^0=(A'+itI)^{-1}$. Spectral calculus gives
\[
  \frac2\pi\int_0^\infty\Rea R_t^0\,dt=\operatorname{sign}(A'),
  \qquad \operatorname{sign}(0)=0 .
\]
The omitted tails
paired with $A'$ cost at most
$(2/\pi)(2^kt_0+\norm{A'}_2^2/t_1)\le 2\zeta$ by integrating
$x^2/(x^2+t^2)$ for each eigenvalue. The resolvent identity gives
\[
 |\Tr A'(R_t^0-R_t)|=\nu|\Tr A'R_t^0\omega R_t|\le\nu/t ,
\]
using $\norm{A'R_t^0}\le1$ and $\Tr\omega=1$. Hence $\nu L\le\zeta$
and the truncation bounds imply
\begin{equation}\label{eq:pair}
 \Tr A'M\ge \norm{A'}_1-6\zeta .
\end{equation}

In the variable $u=\ln t$, define
\[
 D_t=\sqrt{t(\omega+tI)^{-1}},\qquad
 E_t=\sqrt{\omega(\omega+tI)^{-1}},\qquad
 J=C+i(\nu-1)I,\qquad Q_t=iI+E_t J E_t .
\]
Congruence with $(\omega+tI)^{-1/2}$ gives the identity
\begin{equation}\label{eq:pre}
 tR_t=D_t Q_t^{-1}D_t .
\end{equation}
It holds also with hats, replacing $\omega$ by $\widehat T$.
In both cases $\Ima Q_t=D_t^2+\nu E_t^2\ge\nu I$.
In particular the inverse norm is at most $P_0^4$ uniformly in $t$.

\subsection{Stability of the inverse in the weighted norm}
Here is the point at which using only a weighted estimate of the
logarithm matters. Define $m(X)=\norm{\omega^{-1/2}X\sqrt\omega}$.
This is submultiplicative. For two approximations we have
\begin{equation}\label{eq:prod}
 \ws{\widehat X\widehat Y-XY}{\omega}
 \le \norm{\widehat X}\ws{\widehat Y-Y}{\omega}
    +\ws{\widehat X-X}{\omega}\,m(Y).
\end{equation}
Only the ideal right factor requires a bound on $m$.

For a function $g$ of Lipschitz constant $l$ on $[-B,0]$, the
cross-eigenbasis argument from Lemma~\ref{lem:one} gives
$\ws{g(\widehat L_r)-g(L_r)}{r}\le l\eta$. Thus, with weight $\omega$,
the corresponding error is at most $\sqrt2\,l\eta$ for any of the
three sources. Moreover, for $U=\exp(itL_{\tau_j})$ we have
$U\omega U^\dagger\le2\tau_j\le5\omega$, hence $m(U)\le\sqrt5$.
The same holds for its adjoint. The analogous bound for the
$\omega$ evolutions is one.

The scalar functions for $D=D_t$ and $E=E_t$ of $\ln\omega-uI$
are $(1+e^x)^{-1/2}$ and $(1+e^{-x})^{-1/2}$. Both are
$1$-Lipschitz contractions. Thus their weighted errors are at most
$\eta$ and $m(D),m(E)\le1$. Applying \eqref{eq:prod} to the two
orders in $F_j,F_j^\dagger$ and summing absolute coefficients gives,
for $V=F_j$ or $F_j^\dagger$,
\[
 m(V)\le3P_0,\qquad \ws{\widehat V-V}{\omega}\le 6P_0^2\eta .
\]
Applying the same inequality to the two products in $C$ gives
\[
 \norm{\widehat J},\norm J\le3P_0^2,\qquad
 m(J)\le 20P_0^2,\qquad
 \ws{\widehat J-J}{\omega}\le 100 P_0^3\eta .
\]
Consequently for $Q=Q_t$,
\begin{equation}\label{eq:Qerr}
 \ws{\widehat Q-Q}{\omega}\le 200P_0^3\eta .
\end{equation}
An operator norm estimate on this error is unavailable. To control its
action inside the inverse, use $D\sqrt\omega=\sqrt t\,E$ and
\[
 Q^{-1}D\sqrt\omega=\sqrt t\, Q^{-1}E=\sqrt\omega\, D Z_t,
 \quad Z_t=(iI+JE^2)^{-1}=-iI+iJE Q^{-1}E .
\]
The formula follows by multiplication, and $\norm{Z_t}\le4P_0^6$.
In particular $m(Q^{-1}D)\le4P_0^6$. Now expand
\begin{align*}
 \widehat D\widehat Q^{-1}\widehat D-DQ^{-1}D
   ={}&\widehat D\widehat Q^{-1}(\widehat D-D)\\
      &+\widehat D\widehat Q^{-1}(Q-\widehat Q)Q^{-1}D
        +(\widehat D-D)Q^{-1}D .
\end{align*}
The weighted norm is at most
$P_0^4\eta+P_0^4(200P_0^3\eta)(4P_0^6)+4P_0^6\eta
\le1000P_0^{13}\eta$.
The identical argument with $-i$ and $J^\dagger$ applies to the
adjoints, since $C$ and $\widehat C$ are Hermitian. Integrating on
the log scale and using \eqref{eq:precision} gives
\begin{equation}\label{eq:stability}
 \ws{\widehat M-M}{\omega}\le 2\zeta+2000P_0^{14}\eta\le3\zeta .
\end{equation}
This comparison is made once for the entire inverse. It avoids a
weighted error bound growing with the degree of an inversion algorithm.

\subsection{Uniform implementation}
We implement the hatted integral. The remaining implementation errors
are in ordinary operator norm or diamond norm. Since
$\norm{d(tR_t)/du}\le \norm{tR_t}+\norm{t^2R_t^2}\le2$, a mesh
of width at most $\zeta/(4L)$ gives quadrature error at most $\zeta$.
All node positions $u$ and frequencies are polynomially bounded.
Only logarithms of very small scalar endpoints need be represented.
Phase estimation on $\widehat L_\omega$ followed by controlled rotations
and uncomputation gives blocks for $\widehat D,\widehat E$ to any
inverse-polynomial precision, by their scalar Lipschitz bounds.
A selector prepares the linear combinations for $\widehat F_j$.
Products of blocks use independent clean block registers. This provides
a polynomially normalized block for $\widetilde Q_t$ approximating
$\widehat Q_t$ to any inverse-polynomial accuracy. For error at most
$\nu/2$ the inverse error is at most
$2\norm{\widetilde Q_t-\widehat Q_t}/\nu^2$ by the inverse identity.
All scalar coefficients and gates can be computed uniformly with
polynomial precision.

For clarity, an elementary block inversion suffices. Let $U$ encode
$X=\widetilde Q_t/c$ with unit normalization, where $c$ is polynomial,
and let $\Pi$ project onto the zero ancillary block. The compression
of $U^\dagger(I-2\Pi)U$ is $I-2X^\dagger X$. Averaging with the identity
encodes $I-X^\dagger X$ at unit normalization. The series
\[
 \widetilde Q_t^{-1}
 =c^{-1}\sum_{a\ge0}(I-X^\dagger X)^a X^\dagger
\]
has operator tail bounded after degree $p$ by
$(2/\nu)(1-\nu^2/(4c^2))^{p+1}$. Thus the powers, Hermitian parts
and quadrature sum have polynomial cost and polynomial normalization.
Choose errors per node at most $\zeta/(2L)$ including rounding.
This gives a Hermitian block $M'$ with
$\norm{M'-\widehat M}\le3\zeta$, counting truncation and quadrature.

As $\widehat M$ is a contraction, clipping $M'$ to $[-1,1]$ changes it
by at most $3\zeta$. The simulation and phase estimation procedure from
Lemma~\ref{lem:one} implements a binary measurement with observable
$M_{\rm out}$ approximating this clipping to accuracy $\zeta$.
On a clipped eigenvalue estimate $x$ it accepts with probability
$(1+x)/2$. Use ideal controlled calls first, then replace each at a
polynomially smaller diamond error as in that lemma. In total
$\norm{M_{\rm out}-\widehat M}\le7\zeta$.

\begin{proof}[Conclusion of Proposition~\ref{prop:test}]
For Hermitian $X$, Cauchy--Schwarz gives
$|\Tr AX|\le 5\ws{X}{\omega}$ since
$\norm{\omega^{-1/2}A\omega^{-1/2}}\le5$.
Combining \eqref{eq:sur}, \eqref{eq:pair} and \eqref{eq:stability} gives
\[
 \Tr AM_{\rm out}
 \ge \norm A_1-28\zeta-6\zeta-15\zeta-7\zeta
 \ge d(W)-\Delta/2 .
\]
All resource bounds are polynomial in $k$, $1/\Delta$ and the
implementation costs of the three estimated logarithms.
\end{proof}

\section{Constructing the EFI pair}\label{sec:finish}

Compute $\eta$ from \eqref{eq:precision}. Starting with $N=1$, double
$N$ until $K=Nk\ge\max\{\lambda,2^{12}\}$ and
$20\lceil100\log K\rceil/\sqrt N\le\eta$.
This takes a polynomial value of $N$ since $\log(Nk)=O(\log k+N^{1/4})$.
The construction of $P$ is now fixed, independently of a potential
attacker and of any unknown entropy.

Suppose a uniform QPT adversary has advantage at least $1-z$ on $P$
for infinitely many lengths. Its two possible orientations give two
uniform algorithms. At every such length one orientation works in
Lemma~\ref{lem:threshold} for all sources and all thresholds
simultaneously. Lemma~\ref{lem:one} and Proposition~\ref{prop:test}
then give a test on $W$ with advantage at least $d(W)-\Delta/2$.
One of the two fixed orientations works infinitely often, contradicting
\eqref{eq:loss}. This finite choice does not encode a length-dependent
advice string. Alternatively the orientation can be learned by sampling
the two public preparations of $P$. We have proved the eventual bound
\begin{equation}\label{eq:comp}
  \Adv_A(P)<1-z,\qquad z=K^{-24},
\end{equation}
for each uniform test family $A$. Together with~\eqref{eq:stat}, this
proves that $P$ is a $(1-8K^{-100},1-K^{-24})$-weak EFI pair.

\subsection{Uniform quantum XOR}
Take $r=K^{26}$ and let $P^{\oplus r}_x$ encode a uniform $r$-bit
string of parity $x$ by independent uses of $P$. If
$\Gamma=(P_0-P_1)/2$, the half-difference of the XOR states is
$\Gamma^{\otimes r}$. Equations~\eqref{eq:stat} and $2^{-b}\le K^{-100}$
give
\[
 d(P^{\oplus r})=d(P)^r\ge1-8r\,2^{-b}\ge 7/8 .
\]

For clarity we recall the game reduction for uniform quantum parallel
repetition~\cite{BQSY}.
The phase encoding below is the commitment conversion used
in~\cite{BQSY}, following Hhan, Morimae, and
Yamakawa~\cite{HMY}.
Let $\ket{\psi_x}_{BE}$ be the known purifications of $P_x$, and put
\[
 \ket{\Phi_x}=(\ket0\ket{\psi_0}+(-1)^x\ket1\ket{\psi_1})/\sqrt2.
\]
The verifier prepares $\Phi_0$, sends $B$ and tests the returned and
retained registers against $\Phi_1$. This is a three-message game
with an empty first prover message. If the prover applies a unitary $U$
on $B$ and a private workspace $Z$ initialized to $\ket0$, its success is
$\norm{L\ket0}^2$, where
\[
 L=(\bra{\Phi_1}\otimes I_Z)U(\ket{\Phi_0}\otimes I_Z)
   =\Tr_B[(\Gamma\otimes I_Z)U].
\]
Prepare $\Phi_1$ on fresh registers, apply $U^\dagger$, and undo the
preparation of $\Phi_0$ to obtain a block of $L^\dagger$. A Hadamard
test of the block $(I_B\otimes L^\dagger)U$ has acceptance difference
$\Rea\bra0 L^\dagger L\ket0=\norm{L\ket0}^2$ on $P$.
All these circuits are uniform given the uniform prover, so
\eqref{eq:comp} gives computational soundness $1-z$.

Conversely a uniform test with effect $M$ and advantage $v$ on the XOR
pair gives a prover for the parallel game. Run the test coherently,
reflect the output and uncompute. The amplitude for all verifier
projections and return of the private workspace to zero has magnitude
$|\Tr[\Gamma^{\otimes r}(I-2M)]|=v$. The success probability is therefore
at least $v^2$. The uniform repetition theorem gives
\[
 v^2\le (1-z)^r+\negl(\lambda)\le \exp(-K^2)+\negl(\lambda).
\]
The soundness in that theorem may depend on length. In particular, if
$v$ were inverse polynomial infinitely often, its uniform reduction
would have polynomial cost for inverse-polynomial repetition success
and accuracy $z/4$, contradicting \eqref{eq:comp}.

\begin{proof}[Conclusion of Theorem~\ref{th:main}]
We verify the three EFI conditions in Definition~\ref{def:efi} for
$\Sigma=(\sigma_0,\sigma_1)$.

\emph{Efficient generation.}
On input $(1^\lambda,x)$, the amplified generator $\mathsf{Gen}'$
computes the parameters above and prepares
\[
 \sigma_{x,\lambda}=\bigl(P^{\oplus r}_{x,\lambda}\bigr)^{\otimes\lambda},
 \qquad r=K^{26}.
\]
Each block uses a fresh uniform string of parity $x$ and independent
calls to the generator for $P$. All preparations are uniform given
$\mathsf{Gen}$ and $p$, and the total cost is polynomial.

\emph{Statistical farness.}
By the Fuchs--van de Graaf inequalities~\cite{FvdG}, the root fidelity of
the two one-block states is at most $f=\sqrt{1-(7/8)^2}<1$.
Multiplicativity of root fidelity gives
$d(\Sigma_\lambda)\ge 1-f^\lambda=1-\exp(-\Omega(\lambda))$.

\emph{Computational indistinguishability.}
The XOR bound above gives $P^{\oplus r}_0\approx_c P^{\oplus r}_1$.
In a hybrid over the $\lambda$ blocks, a uniform reduction places its
challenge at a uniformly random position and generates the preceding
blocks for bit zero and the following blocks for bit one. By telescoping,
its signed acceptance difference equals that for $\Sigma$ divided by
$\lambda$, up to negligible error from sampling the position. Thus
$\sigma_0\approx_c\sigma_1$, completing the construction of an EFI pair.
\end{proof}

\section{A meta-complexity characterization of uniform EFI}\label{sec:gaph}

A classifier for a gap problem receives one pure state and must decide
whether its description is short or its algorithmic entropy is high.
We use the robust low-complexity condition of Cavalar et al.~\cite{CCC}.
Two parameters play different roles. The entropy gap determines how
many qubits we can discard. The smoothing radius determines how much
statistical separation survives this operation.

\subsection{The promise and the hardness assumptions}

Fix a universal prefix-free machine and a finite universal gate set
containing the Clifford gates and Toffoli. We use the circuit formulation
of G\'acs' universal semidensity matrix~\cite{Gacs,CCC}. For each program
$u$ that outputs a preparation circuit for an $n$-qubit pure state
$\ket{\phi_u}$, include the term $2^{-|u|}\proj{\phi_u}$ in $\mu_n$.
Thus $\Tr\mu_n\le 1$. Writing $D$ for trace distance and identifying
pure states with their projectors, define
\[
 H(\psi)=-\log\bra{\psi}\mu_n\ket{\psi},
 \qquad
 H^\eta(\psi)=\max_{\phi\ \mathrm{pure}:\,D(\phi,\psi)\le\eta}H(\phi).
\]
The smoothing radius in $\mathsf{GapH}^{\eps}$ is $1-\eps$.
We call $\eps$ the \emph{slack}.

\begin{definition}[Weak and strong average-case hardness]\label{def:gaph}
A uniform polynomial-time circuit generator prepares an $n$-qubit pure
state $\ket{\psi_k}$ given $1^\lambda$ and a uniformly random key
$k\in\bits^m$. The lengths $m,n$ and integer thresholds $r,r+g$ are
polynomial-time computable functions of $\lambda$, with
$0\le r<r+g\le n$. Define the two events of
$\mathsf{GapH}^{\eps}(r,r+g)$ by
\[
 L=\{H^{1-\eps}(\psi_k)\le r\},
 \qquad
 R=\{H(\psi_k)\ge r+g\}.
\]
We require balance, meaning that each event has probability
$1/2\pm\negl(\lambda)$. They are disjoint, so the probability of
falling outside the promise is negligible.

A uniform QPT classifier $A$ receives $1^\lambda$ and one copy of
$\ket{\psi_k}$. The key is hidden. With output $0$ denoting $L$, set
\[
 \operatorname{err}_A
 =\Pr[L\ \text{and}\ A(1^\lambda,\psi_k)=1]
  +\Pr[R\ \text{and}\ A(1^\lambda,\psi_k)=0].
\]
The problem is \emph{weakly hard with error $q$} on this family if
every such $A$ satisfies $\operatorname{err}_A\ge q(\lambda)$ for
all sufficiently large $\lambda$. It is \emph{strongly hard} if every
such $A$ satisfies $\operatorname{err}_A\ge 1/2-\negl_A(\lambda)$.
\end{definition}

Let $\rho_L,\rho_R$ be the averages conditioned on the two events.
By balance and closure under complement, strong hardness is equivalent
to $\rho_L\approx_c\rho_R$. Neither conditional average is assumed to
be efficiently preparable. The quantifier over lengths is the same as
in Definition~\ref{def:weak}.

\begin{theorem}[Weak and strong hardness of $\mathsf{GapH}$]\label{th:gaph}
Fix an integer $d\ge 1$, put $q=\lambda^{-d}$, and let $g$ be
polynomially bounded and polynomial-time computable. Suppose eventually
\[
 g\ge 4(d+2)\lceil\log\lambda\rceil,
 \qquad 2^{-\lambda}\le\eps\le q/4 .
\]
The following statements are equivalent.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item Uniform EFI pairs exist.
\item For some $r$ and some balanced uniform family,
$\mathsf{GapH}^{\eps}(r,r+g)$ is strongly hard.
\item For some $r$ and some balanced uniform family,
$\mathsf{GapH}^{\eps}(r,r+g)$ is weakly hard with error $q$.
\end{enumerate}
The family and the threshold $r$ may change between statements.
\end{theorem}

For $\eps=2^{-\lambda}$ and $g=\omega(\log\lambda)$ satisfying
the efficiency conditions above, any inverse-polynomial error lower
bound suffices. Indeed, we may first choose $d$ large enough that
$\lambda^{-d}$ is at most the given error bound. For a logarithmic
gap, the theorem makes the dependence on $d$ explicit.

\subsection{From weak classification hardness to a weak EFI pair}

Let $\rho=\E_k\proj{\psi_k}$ be the unconditional average and write
$\pi_j=I/2^j$ for the maximally mixed state on $j$ qubits. For
$\ell=\lfloor(n+r+g/2)/2\rfloor$, define the channel
\[
 \mathcal E(X)=\E_U\bigl[\proj{U}\otimes
    \Tr_B(UXU^\dagger)\bigr],
 \qquad |B|=2^{n-\ell},
\]
where $\ket U$ records a classical description of a random Clifford,
sampled as in Section~\ref{sec:split}, and $|B|$ denotes dimension.
Our candidate pair is
\[
 W=\bigl(\mathcal E(\rho),\mathcal E(\pi_n)\bigr).
\]
Both states are uniformly preparable. We estimate the statistical and
computational distances separately.

\paragraph{The high-complexity contribution.}
A program can encode $\lambda$ in at most $2\log\lambda+O(1)$ bits
using a self-delimiting code, read exactly $m(\lambda)$ further bits,
and output the corresponding preparation circuit. Summing the
contributions of these programs gives, for a constant $c>0$
depending on the generator,
\begin{equation}\label{eq:gaph-code}
 \mu_n\succeq c\lambda^{-2}\rho
 \succeq c\lambda^{-2}\Pr[R]\,\rho_R .
\end{equation}
Averaging the high-complexity inequality over $R$ now gives
\[
 c\lambda^{-2}\Pr[R]\Tr(\rho_R^2)
 \le \Tr(\mu_n\rho_R)\le 2^{-r-g}.
\]
This purity bound uses only a description of the unconditional sampler.

For any state $\gamma$, the two-copy Clifford calculation in the proof
of Lemma~\ref{lem:split} gives
\[
 \E_U\norm{\Tr_B(U\gamma U^\dagger)-\pi_\ell}_2^2
 \le 2\cdot 2^{\ell-n}\Tr(\gamma^2).
\]
Indeed, for an exactly uniform Clifford, the coefficients of $1$ and
$\Tr(\gamma^2)$ in the expected output purity are at most $2^{-\ell}$
and $2^{\ell-n}$, respectively. Subtracting $2^{-\ell}$ and using the
factor-two bound on the sampling probabilities proves the estimate.
The seed is classical, so the trace distance is the mean of the
distances in its blocks. By Cauchy--Schwarz,
\begin{equation}\label{eq:gaph-high}
 \begin{aligned}
 e&:=D\bigl(\mathcal E(\rho_R),\mathcal E(\pi_n)\bigr)\\
 &\le \tfrac12\sqrt{2\cdot 2^{2\ell-n}\Tr(\rho_R^2)}
   =O(\lambda\,2^{-g/4}).
 \end{aligned}
\end{equation}

\paragraph{The low-complexity contribution.}
Let $P$ be the spectral projector of $\mu_n$ onto eigenvalues at least
$2^{-r}$. Its rank is at most $2^r$. For every low-complexity input,
\begin{equation}\label{eq:gaph-mass}
 w=\bra{\psi_k}P\ket{\psi_k}>(1-\eps)^2 .
\end{equation}
Indeed, if $w<1$, the normalized projection of $\ket{\psi_k}$ onto
the orthogonal complement of $P$ has complexity strictly greater than
$r$ and lies at trace distance $\sqrt w$ from $\ket{\psi_k}$.
It must lie outside the smoothing ball. The case $w=1$ is immediate.

Given the public seed, consider the projector $Q_U$ onto the support
of $\Tr_B(UPU^\dagger)$. Since $Q_U\otimes I_B\succeq UPU^\dagger$,
this test accepts each low input with probability at least
$(1-\eps)^2$. Its rank is at most $2^{r+n-\ell}$, so it accepts
$\pi_\ell$ with probability at most $2^{r+n-2\ell}\le 4\,2^{-g/2}$.
This test only witnesses statistical distance. Consequently,
\begin{equation}\label{eq:gaph-stat}
 d(W)\ge \tfrac12(1-\eps)^2-4\,2^{-g/2}-\negl(\lambda).
\end{equation}

\paragraph{The computational bound.}
Fix a uniform test $\mathcal D$ for $W$ and write $a_L,a_R$ for
its acceptance probabilities on the two conditional averages after
$\mathcal E$. A classifier can apply $\mathcal E$ to its input and
predict $L$ on acceptance. Its error and that of its complement are
$(1-a_L+a_R)/2$ and $(1+a_L-a_R)/2$, respectively, up to negligible
terms. Applying weak hardness to both fixed classifiers gives
$|a_L-a_R|/2\le 1/2-q+\negl(\lambda)$. By balance and
\eqref{eq:gaph-high},
\[
 \Adv_{\mathcal D}(W)
 \le \tfrac12|a_L-a_R|+e+\negl(\lambda).
\]
Combining with \eqref{eq:gaph-stat} yields
\begin{equation}\label{eq:gaph-gap}
 d(W)-\Adv_{\mathcal D}(W)
 \ge q-\eps+\tfrac12\eps^2
      -4\,2^{-g/2}-O(\lambda\,2^{-g/4})-\negl(\lambda).
\end{equation}
Under the hypotheses of Theorem~\ref{th:gaph}, the last three losses
are $o(q)$. Thus every fixed uniform test eventually loses at least
$q/2$ relative to $d(W)$. Taking $\alpha=d(W)$ and
$\beta=\max\{0,d(W)-q/2\}$, Theorem~\ref{th:main} proves
$(3)\Rightarrow(1)$.

\subsection{From uniform EFI to strong hardness}

We first explain why the single-copy pseudorandom state construction
of Batra~\cite{Batra} applies to the uniform security convention used
here. We then use the two branches of the sampler of Cavalar et
al.~\cite{CCC}, choosing the stretch to cover both the entropy gap
and the smoothing loss.

\begin{lemma}\label{lem:uniform-prs}
If uniform EFI pairs exist, then for any polynomial-time computable,
polynomially bounded positive integer $h=h(\lambda)$, there is a
uniform family of pure states $\ket{G(k)}$ on $n$ qubits with
$s$-bit keys such that
\[
 n-s\ge h,\qquad \E_{k\in\bits^s}\proj{G(k)}\approx_c\pi_n .
\]
\end{lemma}
\begin{proof}
Start with a uniform EFI pair $(\rho_0,\rho_1)$ at trace distance
$1-\negl(\lambda)$, as guaranteed by Theorem~\ref{th:main}.
Batra's construction~\cite{Batra} gives pure states with positive
stretch. Its security proof allows nonuniform tests. We give the
uniform reduction for the computational steps of that proof.

With $F$ a one-qubit flag, the two states used in a prefix replacement
are
\[
 A_{RF}=\tfrac12\sum_{b=0}^1\rho_b\otimes\proj b,
 \qquad B_{RF}=\tfrac12(\rho_0+\rho_1)\otimes\pi_1 .
\]
In Batra's array of $t$ independent rows and $N$ columns, let
$\mathcal H_i$ retain the first $i$ extracted columns and replace
the rest by independent maximally mixed registers, keeping the
public shifts and seeds. Let $\mathcal W_i$ use the corresponding
prefix witnesses in all $t$ rows before extraction. The statistical
extraction bound of~\cite{Batra} gives, simultaneously for all $i$,
\[
 D(\mathcal W_i,\mathcal H_{i-1})\le
 e_\lambda=2^{-\lambda}+2^{-\lambda^2}.
\]
Here $\mathcal H_0$ is maximally mixed. Averaging the independent
Pauli mask on the unused qubits tensors $\mathcal H_N$ with a
maximally mixed state, which a test can prepare locally.

Fix a uniform test $T$ on the retained registers and denote its
acceptance probability on $X$ by $T(X)$. Choose $i$ uniformly in
$\{1,\ldots,N\}$ and a row $u$ uniformly in $\{1,\ldots,t\}$.
Use witness prefixes before row $u$ and actual prefixes after it.
For row $u$, sample its shift as in the construction. Within each
source block the registers occur in the order $R,F,E$, where $E$
purifies the state on $R$ for each flag value. The actual and
witness prefixes differ only if column $i$ lands on the flag.
In that case insert the challenge
$A_{RF}$ or $B_{RF}$, tracing out any initial qubits omitted by
the shift. Otherwise prepare the common prefix and ignore the
challenge. All earlier blocks, other rows, and subsequent extraction
operations are uniformly preparable given $i,u$.

Apply $T$ to the resulting registers and call this flag test $S$.
Writing $v=T(\mathcal H_N)-T(\mathcal H_0)$, we have
\[
 S(A_{RF})-S(B_{RF})
 =\frac{1}{Nt}\sum_{i=1}^N
   \bigl(T(\mathcal H_i)-T(\mathcal W_i)\bigr)
 =\frac{v}{Nt}\ \pm\ \frac{e_\lambda}{t},
\]
up to negligible error from rounding the random choices. The first
equality telescopes over rows, and the second over columns.
On input $\rho_b$, append a fresh fair bit $a$ as the flag, run
$S$, and flip its output if $a=1$. The signed difference between
$b=0$ and $b=1$ is $2(S(A_{RF})-S(B_{RF}))$.
Uniform EFI security therefore makes $v$ negligible. The reduction
chooses neither a distinguished hybrid nor a sign as advice.

Finally, concatenate $h$ independent outputs with independent keys.
The stretches add. A uniform test can embed a challenge at a random
block, filling earlier blocks with generator outputs and later blocks
with maximally mixed states. Its signed difference is the endpoint
difference divided by $h$, up to negligible sampling error.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:gaph}]
Apply Lemma~\ref{lem:uniform-prs} with $h=g+4\lambda$ and set
$r=s+2\lambda$. A uniform key consists of a fair bit $b$ and a
uniform $z\in\bits^n$. The sampler outputs
\[
 \ket{\psi_{b,z}}=
 \begin{cases}
   \ket{G(z_1\cdots z_s)} & b=0,\\
   \ket z & b=1 .
 \end{cases}
\]
Each key gives a pure state. The two branch averages are
computationally indistinguishable by the lemma.

For $b=0$, the individual program in \eqref{eq:gaph-code} for
the generator $G$ gives
$\mu_n\succeq c\lambda^{-2}2^{-s}\proj{G(k)}$.
Every pure $\phi$ at distance at most $1-\eps$ from $G(k)$
has squared overlap at least $2\eps-\eps^2\ge\eps$. Hence
\[
 H^{1-\eps}(G(k))
 \le s+2\log\lambda+\log(1/\eps)+O(1)\le r
\]
eventually, since $\eps\ge 2^{-\lambda}$. For $b=1$, the trace bound
on $\mu_n$ gives
\[
 \Pr_z[H(z)<r+g]
 =\Pr_z[\bra z\mu_n\ket z>2^{-r-g}]
 \le 2^{r+g-n}\le 2^{-2\lambda}.
\]
Thus the two complexity labels agree with the hidden branches except
with negligible probability. This proves balance and changes each
classifier's error by at most a negligible amount. Indistinguishability
of the branch averages proves $(1)\Rightarrow(2)$. Finally,
$(2)\Rightarrow(3)$ follows from $q=o(1)$.
\end{proof}

\subsection{Why the smoothing parameter matters}

For any fixed $0<\eps_0<1$, strong hardness with slack $\eps_0$
is also equivalent to uniform EFI for the gaps in
Theorem~\ref{th:gaph}. The preceding sampler still works because
the smoothing ball shrinks. In the other direction, strong hardness
gives negligible $|a_L-a_R|$. Equations~\eqref{eq:gaph-high}
and~\eqref{eq:gaph-stat} then give a weak EFI gap of at least
$(1-\eps_0)^2/2-o(1)$.

An arbitrary inverse-polynomial error bound at fixed slack has a
different interpretation. The following family achieves even a
constant error lower bound against \emph{unbounded} classifiers.
Choose a constant $t$ with $\delta=2^{-t}$ and
$\sqrt{2\delta}<\eps_0/2$. For a uniform $z\in\bits^\lambda$ and
an independent uniform sign, choose with equal probabilities between
\[
 \ket{\ell_{z,\pm}}=2^{-t/2}
   \left(\sum_{x\in\bits^t\setminus\{0^t\}}\ket{x,0,0^\lambda}
                  \ \pm\ \ket{0^t,1,z}\right),
 \qquad
 \ket{h_z}=\ket{0^t,1,z}.
\]
These states have uniform preparation circuits. The first state
is within $\sqrt{2\delta}$ of
$\ket{+}^{\otimes t}\ket{0,0^\lambda}$. Every state in its
smoothing ball is therefore within $1-\eps_0/2$ of this fixed
simple state, and has complexity $O(\log\lambda)$ by the same
program bound. Take $r=\lfloor\lambda/4\rfloor$ and any $1\le g\le r$, including
the logarithmic gap in Theorem~\ref{th:gaph}. The second state
has complexity at least $r+g$ except with negligible probability,
since the $\ket{h_z}$ are orthogonal.

Averaging the sign cancels the cross terms. The low branch average
is $(1-\delta)\tau+\delta\,\E_z\proj{h_z}$ for a state $\tau$.
The common component forces error at least
$\delta/2-\negl(\lambda)$ on a single copy, regardless of running
time. This is why the weak formulation ties the slack to the
target error in \eqref{eq:gaph-gap}.

\end{document}